\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Differential independence of algebraic pullbacks of a divisor cotangent kernel},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\M}{\mathcal M}
\newcommand{\K}{\mathcal K}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\e}{\mathrm e}
\newcommand{\D}{\partial}
\newcommand{\abs}[1]{\left|#1\right|}
\allowdisplaybreaks[2]
\begin{document}
\title[Differential independence of divisor kernel pullbacks]{Differential independence of algebraic pullbacks of a divisor cotangent kernel}
\author{Rui Hao}
\dedicatory{\upshape This is the fifth paper in the series \emph{Complex Geometry of Integers}.\\The poles of the kernel mark the composite integers and their negatives.}
\begin{abstract}
An odd meromorphic kernel obtained by summing regularized cotangents has residue
$\tau(n)-2$ at every integer $n\geq 2$, where $\tau$ counts the positive divisors.
We prove that its compositions with nonconstant algebraic functions, taken up
to sign in the argument, are jointly differentially algebraically independent.
On a connected Riemann surface the same conclusion holds over its full
meromorphic function field precisely for distinct arguments up to sign
that each have a pole. The proof separates the two Bessel series in
Koshliakov's formula. A sectorial uniqueness argument controls cancellations
between products at different exponential scales. Projections indexed by
squarefree integers then distinguish arguments with identical polar parts,
including those whose phases differ by imaginary constants.
\end{abstract}
\maketitle

\section{Introduction}

For an integer $e\geq 2$ put
\[
 C_e(z)=\frac{\pi}{e}\cot\frac{\pi z}{e}
 -\frac1z-\frac1{z-e}-\frac1{z+e},
 \qquad B(z)=\sum_{e=2}^{\infty} C_e(z).
\]
The subtractions remove the poles at $0$ and at the two nearest nonzero
multiples of $e$. Write $P_n(z)=(z-n)^{-1}+(z+n)^{-1}$. The partial fraction
expansion of the cotangent gives
\begin{equation}\label{eq:res}
 B(z)=\sum_{e,j\geq2}P_{ej}(z)
     =\sum_{n\geq2}(\tau(n)-2)P_n(z).
\end{equation}
Indeed, on any compact set the terms of sufficiently large index satisfy
$|P_n(z)|\leq Cn^{-2}$, and $\sum_{e,j\geq2}(ej)^{-2}<\infty$.
Thus $B$ is an odd meromorphic function on $\C$ with simple poles exactly
at the positive composite integers and their negatives.

For a differential field $(F,\D)$, functions $f_1,\ldots,f_m$ in a common
differential extension are \emph{differentially independent} over $F$ if
all the indexed elements $\D^j f_i$, $1\leq i\leq m$, $j\geq0$, are
algebraically independent over $F$. An individual function is
\emph{differentially algebraic} over $F$ if its derivatives, including
order zero, satisfy some nonzero polynomial relation over $F$.

\begin{theorem}\label{th:alg}
Let $g_1,\ldots,g_m$ be nonconstant algebraic function germs over $\C(z)$
on a common ordinary open set. Assume $g_i\ne\pm g_j$ for $i\ne j$.
Then the family $B(g_i)$ is differentially independent over $\C(z)$ for
$\D=\dd/\dd z$. The family of pullback coefficients $g_i' B(g_i)$
is likewise differentially independent. Each assertion persists on
adjoining any germs differentially algebraic over $\C(z)$ to the base field.
\end{theorem}

For instance, arbitrary distinct translates $B(z+c_i)$ are independent
even in the presence of periodic cotangents in the coefficient field.
The result also applies to $B(z^3)$, $B(z^3+1/z)$ and $B(\sqrt{z})$
together. At infinity the first two arguments have identical principal
parts. This coincidence makes a comparison based solely on leading
exponential rates insufficient.

Let $X$ be a connected Riemann surface, $F=\M(X)$ its field of meromorphic
functions and $z\in F$ nonconstant. The quotient $\D f=\dd f/\dd z$
defines a meromorphic derivation even at branch points. Given finitely many
nonconstant $g_i\in F$, let $U$ be the complement of their pole sets.
Each $B(g_i)$ is meromorphic on $U$. Relations are interpreted in
$\M(U)$ or on a nonempty open subset, with coefficients restricted from $X$.

\begin{theorem}\label{th:surface}
The family $B(g_1),\ldots,B(g_m)$ is differentially independent over
$\M(X)$ if and only if
\begin{enumerate}
\item each $g_i$ has at least one pole on $X$, and
\item $g_i\ne\pm g_j$ for $i\ne j$.
\end{enumerate}
The same criterion holds for the family $(\D g_i)B(g_i)$.
No common pole is required.
\end{theorem}

For compact $X$ every nonconstant meromorphic function has a pole.
On an open surface a holomorphic argument $g$ already gives
$B(g)\in\M(X)$. For example $g(z)=z$ has a pole on the sphere and
is holomorphic on the plane.

\subsection*{Relation to earlier work}
Koshliakov's divisor kernel \cite{Ko} and its partial fraction expansion,
also presented in \cite[Section 1]{DG}, give the Bessel representation
used below. Ostrowski's theorem on generalized Dirichlet series
\cite[Theorem 1]{Os} yields a finite-basis restriction on the exponents of
an absolutely convergent Dirichlet series satisfying an algebraic
difference-differential equation. Our use of additive functionals on
exponents is related to that restriction and to the variations of convergent
exponential series in the recent preprint \cite[Sections 2--3]{Hel}.
Here the exponents are polynomials of several degrees, and distinct summands
can have identical exponential factors. Their coefficients contain
variable Bessel amplitudes.

First we prove that each group with a given total polynomial exponent
vanishes separately in a putative differential relation. The crucial
input is a uniqueness property for finite expressions in functions of
different Gevrey orders. We give a direct proof by the maximum principle,
in the setting of multisummability studied in \cite{Bal}. We then use
squarefree indices to produce a family of linearized identities.
Evaluation at one finite point recovers the full Bessel arguments.
An elementary mean-square calculation separates all residual oscillations.

\section{Reduction to a local Bessel series}

\subsection{The divisor identity}
Define, in the respective right half-planes,
\[
 G(x)=\frac{x}{\pi}\sum_{n\geq1}\frac{\tau(n)}{n^2+x^2},
 \qquad
 H(W)=\sum_{n\geq1}\tau(n) K_0(\sqrt n\,W),
\]
where $K_0(y)=\int_0^\infty \exp(-y\cosh v)\,\dd v$ for $\re y>0$.
We take principal branches for $\sqrt x$ and $\log x$.
Equation \eqref{eq:res} gives
\begin{equation}\label{eq:ct}
 B(\ii x)=-2\pi\ii G(x)
 -2\left(\pi\cot(\pi\ii x)-\frac1{\ii x}\right)+P_1(\ii x).
\end{equation}
The term $P_1$ corrects the value $\tau(1)-2=-1$ introduced by
extending the sum to $n=1$.

\begin{lemma}[Koshliakov's identity]\label{lem:ko}
For $\re x>0$ one has
\begin{equation}\label{eq:ko}
 G(x)=\gamma+\frac12\log x+\frac{1}{4\pi x}
   +2\sum_{\epsilon=\pm1} H(4\pi\e^{\epsilon\ii\pi/4}\sqrt x).
\end{equation}
Here $\gamma$ is Euler's constant.
\end{lemma}

\begin{proof}
We include a derivation to fix the normalization of both Bessel terms.
For real $x>0$, termwise Mellin transformation in $-1<\re s<0$ gives
\[
 \int_0^\infty x^{s-1}G(x)\,\dd x
   =\frac{\zeta(1-s)^2}{2\cos(\pi s/2)}.
\]
Absolute convergence follows by substituting $x=nu$ and summing
$\tau(n)n^{\re s-1}$. Shift the inversion line to $1<\re s<2$.
The exponential decay of the reciprocal cosine and polynomial
vertical-strip bounds for $\zeta$ justify the shift. The residues of
the integrand, including $x^{-s}$, at $0,1$ are respectively
$-\gamma-\frac12\log x$ and $-1/(4\pi x)$. Moving to the right subtracts
both residues. On the new line the functional equation gives
\[
 \frac{\zeta(1-s)^2}{2\cos(\pi s/2)}
 =2(2\pi)^{-2s}\Gamma(s)^2\cos(\pi s/2)\zeta(s)^2.
\]
Expanding the absolutely convergent Dirichlet series and the cosine
leaves the inverse Mellin transform of $\Gamma(s)^2$ at
$y=(2\pi)^2nx\e^{\pm\ii\pi/2}$. For positive $y$ the transform is
$\int_0^\infty \e^{-u-y/u}\,\dd u/u=2K_0(2\sqrt y)$ by multiplicative
convolution. Stirling's formula continues the inversion to
$|\arg y|<\pi$. This proves \eqref{eq:ko} on the positive axis.
On compact subsets of $\re x>0$ both Bessel arguments have real parts
bounded below by a positive constant. The integral for $K_0$ and
$\cosh v\geq1+v^2/2$ give normal convergence there, proving the identity
by continuation.
\end{proof}

\subsection{A local independence theorem}
Write $\K=\C(\{t^{-1}\})$ for the fraction field of convergent power
series in $1/t$. Its elements are meromorphic germs at infinity, with
derivation $D=\dd/\dd t$. For a germ $W$ with a pole at infinity denote
its strictly positive powers of $t$ by $[W]_{>0}$. All sectorial identities
below concern sufficiently large $|t|$.

\begin{theorem}\label{th:bessel}
Suppose $W_1,\ldots,W_h\in\K$ are pairwise distinct and
\[
 W_a(t)=w_at^{k_a}+O(t^{k_a-1}),\qquad
 k_a\in 2\mathbb Z_{>0},\qquad \re w_a>0.
\]
The functions $H(W_a(t))$ are differentially independent over $\K$
on a common sector about the positive ray.
\end{theorem}

Theorem~\ref{th:bessel} allows equality of $[W_a]_{>0}$ for several $a$.
The restriction to even orders makes all amplitude series Laurent
series with integral exponents. A fourth-root change of coordinate at
each pole will ensure this condition. We prove the theorem in the next
three sections.

\section{Uniqueness across different Gevrey orders}

For $k\in\mathbb Z_{>0}$ consider a function $u$ holomorphic on a
neighborhood of $S(\theta,r_0)=\{t:|\arg t|\leq\theta,\ |t|\geq r_0\}$,
where $\pi/(2k)<\theta<\pi$. We use the uniform estimate
\begin{equation}\label{eq:gev}
 \abs{u(t)-\sum_{n=0}^{N-1}a_nt^{-n}}
   \leq C A^N N^{N/k}|t|^{-N}\qquad (N\geq1).
\end{equation}
We call $k$ the level of this estimate. We allow a preliminary
multiplication by a fixed integral power of $t$. Convergent Laurent
germs satisfy the resulting condition at every level.

\begin{lemma}\label{lem:uniq}
Let $F$ be a polynomial expression in finitely many functions with
estimates \eqref{eq:gev}, possibly at different levels and on different
sectors, all centered on the positive ray. If its formal Laurent series is
zero, $F$ vanishes identically on a common sector.
\end{lemma}

\begin{proof}
Multiplying $F$ by a sufficiently large negative power of $t$ makes
it a polynomial in bounded functions satisfying \eqref{eq:gev} and
$t^{-1}$. Order the levels as $k_1<\cdots<k_m$. Choose strictly decreasing
angles $\theta_j>\pi/(2k_j)$ within the allowed angles at each level.
These can be taken arbitrarily close to the respective thresholds.
Write $S_j=S(\theta_j,r_0)$, increasing $r_0$ whenever necessary.

For large $r$ put $N_l(r)=\lfloor\eta r^l\rfloor$, with a fixed small
$\eta>0$. On $S_j$ with $|t|\geq r$ define $F_{j,r}$ by replacing
each factor of level $l>k_j$ by its sum through index $N_l(r)-1$.
Comparing the truncations in \eqref{eq:gev} at $n$ and $n+1$ along the
positive axis gives $|a_n|\leq C A^n n^{n/l}$ for $n\geq1$.
Choose $\eta$ so that $A\eta^{1/l}\leq 1/4$ for every factor.
Each retained term is bounded by $C4^{-n}$ whenever $|t|\geq r$.
Thus all $F_{j,r}$ are uniformly bounded on their stated domains.

For $j<m$ put $s=k_{j+1}$. There are positive constants $C,c$ independent
of $r$ and $R$ such that
\begin{align}
 |F_{j,r}-F_{j,R}|&\leq C\e^{-c r^s}
    &&(R\geq r,\ t\in S_j,\ |t|\geq R),\label{eq:changeR}\\
 |F_{j,r}-F_{j+1,r}|&\leq C\e^{-c r^s}
    &&(t\in S_{j+1},\ |t|\geq r).\label{eq:changej}
\end{align}
The first estimate sums finite geometric tails beginning at $N_l(r)$
for $l\geq s$. The second applies \eqref{eq:gev} to the restored factors
of level $s$ on their own sector. The other factors are bounded.

On $S_1$ at $|t|=2r$ we have $|F_{1,r}|\leq C\e^{-c r^{k_1}}$.
Indeed, truncate all factors at the common length $N_{k_1}(r)$.
The cost for level $k_1$ follows from \eqref{eq:gev}, and for higher
levels from the geometric tails already obtained. In the resulting
polynomial all powers of $t^{-1}$ below this length cancel. The remaining
terms are bounded by a finite sum of convolutions of geometric sequences,
whose tails from index $N$ are $O(2^{-N})$.

We now transfer an estimate to the next sector. Suppose
\begin{equation}\label{eq:dec}
 |F_{j,r}(t)|\leq C\e^{-c r^p}
 \quad\text{for } |t|=2r,\quad |\arg t|\leq\theta,\quad
 \rho=\pi/(2\theta)<p
\end{equation}
for all sufficiently large $r$, with $\theta>\theta_{j+1}$ and $j<m$.
For $p<s$ take $R=r^{s/p}$. By \eqref{eq:changeR} and
\eqref{eq:dec} applied at $R$, the bound for $F_{j,r}$ on $|t|=2R$
is $C\e^{-c' r^s}$. In the annular sector $r<|t|<2R$ of half-angle
$\theta$, the harmonic function
\[
 b(t)=
 \frac{|t|^\rho-r^{2\rho}|t|^{-\rho}}
      {(2R)^\rho-r^{2\rho}(2R)^{-\rho}}\cos(\rho\arg t)
\]
vanishes on the sides and inner arc and belongs to $[0,1]$ on the
outer arc. By subharmonicity,
$\log|F_{j,r}|\leq\log C-c' r^s b(t)$ there, taking $C$ also to
bound the whole family. At $|t|=2r$ on any strictly narrower sector,
$b(t)\gg(r/R)^\rho$. We have improved $p$ to
\[
 p'=s-\rho(s/p-1),\qquad p'-p=(s-p)(1-\rho/p)>0.
\]

To control the angular loss, reserve a half-angle $\theta_*$ strictly
between $\theta$ and $\max\{\theta_{j+1},\pi/(2p)\}$, where $p$ is
the initial exponent in \eqref{eq:dec}. The iteration with
$\rho_*=\pi/(2\theta_*)$ in place of $\rho$ gives lower bounds for
the improved exponents as long as the angles stay above $\theta_*$.
These lower bounds increase to $s$, since their only possible limit
above $\rho_*$ is $s$. Thus finitely many steps suffice to exceed
$\pi/(2\theta_{j+1})$. Divide the available angular loss among those
steps. If the initial exponent already exceeds this threshold,
no improvement is needed. Estimate \eqref{eq:changej} now gives
\eqref{eq:dec} at $j+1$ with exponent $\min(p,s)$ using the resulting
$p$ and half-angle $\theta_{j+1}$.

Starting at $k_1$ and repeating gives \eqref{eq:dec} for $F_{m,r}=F$
with $p>\rho$. Fix the inner radius and let $R\to\infty$ in the same
barrier argument. At a fixed interior point $b(t)\gg_t R^{-\rho}$,
while on $|t|=2R$ the upper bound on $\log|F|$ is $\log C-cR^p$.
Consequently $F$ vanishes at each interior point.
\end{proof}

\section{Separation of polynomial exponents}

For the germs in Theorem~\ref{th:bessel} put
\[
 L_a=[W_a]_{>0},\qquad
 h_{a,n}(t)=K_0(\sqrt n\,W_a(t)),\qquad
 F_a(t)=H(W_a(t))=\sum_{n\geq1}\tau(n)h_{a,n}(t).
\]
We first hold $n$ fixed and obtain estimates on sectors depending
on the level. Later we sum over $n$ on a single narrower sector.

\begin{lemma}\label{lem:amp}
For fixed $a,n,j$ the amplitude
$\e^{\sqrt n L_a(t)}D^jh_{a,n}(t)$ is a finite sum of functions
satisfying \eqref{eq:gev} at level $k_a$, up to integral powers of $t$.
\end{lemma}
\begin{proof}
Let $k=k_a$, $W=W_a$, $w=w_a$ and $y=\sqrt n\,W(t)$. The normalized
Bessel function has the representation
\begin{equation}\label{eq:K0}
 A(y)=\sqrt{\frac{2y}{\pi}}\,\e^y K_0(y)
   =\frac1{\sqrt\pi}\int_0^\infty
    \e^{-v}v^{-1/2}\left(1+\frac{v}{2y}\right)^{-1/2}\,\dd v.
\end{equation}
For real $y>0$ substitute $v=y(\cosh u-1)$ in the defining integral.
The right side gives continuation to the slit plane $|\arg y|<\pi$.
On $|\arg y|\leq\pi-\delta$, $|1+\lambda v/(2y)|$ has a positive
lower bound depending only on $\delta$ for $v\geq0$, $0\leq\lambda\leq1$.
Taylor's integral remainder for the last factor therefore gives
\[
 A(y)=\sum_{b=0}^{N-1} c_b y^{-b}+R_N(y),\quad
 c_b=\binom{-1/2}{b}\frac{\Gamma(b+1/2)}{2^b\sqrt\pi},\quad
 |R_N(y)|\leq C_\delta^{N+1}\Gamma(N+1/2)|y|^{-N}.
\]
In particular $c_0=1$.

Since $|\arg w|<\pi/2$, choose $\theta>\pi/(2k)$ with
$|\arg w|+k\theta<\pi$. On a slightly larger sector for large $|t|$
we have $|\arg y|\leq\pi-\delta$ and $|y|\asymp |t|^k$.
Write $y=t^k V(1/t)$ with $V(0)\ne0$. The function
\[
 t^{k/2}\e^{\sqrt n L_a}h_{a,n}
   =\sqrt{\frac{\pi}{2V(1/t)}}\,
        \e^{-\sqrt n(W-L_a)} A(y)
\]
has a convergent prefactor in $1/t$ at zero. For target length $M$
take $N=\lceil M/k\rceil$. The displayed remainder after substitution
is bounded by $C^{M+1} M^{M/k}|t|^{-M}$, by the gamma estimate and
$|t|\geq1$. For each $b<N$ multiply the prefactor by $V^{-b}$.
On one fixed disk in $1/t$ its supremum is at most $C_1^{b+1}$.
Cauchy's estimate, truncating this product at length $M-kb$ and
restoring $t^{-kb}$, adds an error bounded in total by
\[
 C_2^{M+1}|t|^{-M}\sum_{b<N}\Gamma(b+1/2)
    \leq C_3^{M+1}M^{M/k}|t|^{-M}.
\]
This gives \eqref{eq:gev} for the normalized function. Derivatives
preserve the estimate on slightly smaller sectors by applying Cauchy's
formula to the remainder on circles of radius $c|t|$, with $c$ fixed
and small. More explicitly, differentiating a truncation of length $M$
a fixed $j$ times bounds the error by
$C_j A_j^M M^{M/k}|t|^{-M-j}$, and differentiates the powers term by
term. Differentiating the removed factors contributes only Laurent
polynomials after the exponential is restored. The integer $k/2$
ensures that all resulting powers are integral.
\end{proof}

For any fixed $\eta\in(0,1)$ and finitely many derivative orders, on
a sufficiently small sector about the positive ray one has uniformly in $n$
\begin{equation}\label{eq:uniform}
 \tau(n)|D^j h_{a,n}(t)|
 \leq C_\eta |t|^{C_\eta}(1+n)^{C_\eta}
   \exp\bigl(-(1-\eta)\sqrt n\,\re(w_a)|t|^{k_a}\bigr).
\end{equation}
Indeed, on circles of small radius proportional to $|t|$ around
such $t$, one has $\re W_a\geq(1-\eta)\re(w_a)|t|^{k_a}$.
The integral for $K_0$, the inequality $\tau(n)\leq2\sqrt n$ and
Cauchy's formula give \eqref{eq:uniform}. In particular the series
and its fixed derivatives converge normally there.

\begin{proposition}\label{prop:sep}
Expand a polynomial relation
\[
 Q\bigl((D^j F_a)_{a,j}\bigr)=0,\qquad
 Q\in\K[(X_{a,j})_{1\leq a\leq h,\,0\leq j\leq J}],
\]
using the series for the $F_a$. Group terms according to the polynomial
\begin{equation}\label{eq:phases}
 L(t)=\sum_{\nu=1}^{d}\sqrt{n_\nu}\,L_{a_\nu}(t)
\end{equation}
of the corresponding product, allowing the empty sum.
Each group consists of finitely many terms and vanishes identically.
\end{proposition}

\begin{proof}
All products have $d\leq\deg Q$. There are countably many polynomials
\eqref{eq:phases}. After a sufficiently small rotation $t=\e^{\ii\phi}T$,
any two unequal coefficients of the same positive degree in any two
polynomials have unequal real parts in the new coordinate. Indeed,
the exceptional angles for a nonzero difference $c$ in degree $j$
solve $\re(c\e^{\ii j\phi})=0$. We also keep all leading real parts
positive. Rotation scales the derivation by a constant and preserves
$\K$. Relabel the coordinate $t$ and use the rotated $W_a,w_a,L_a$
throughout the proof.

Compare the vectors of real coefficients in descending order of degree,
padding with zeros up to $K=\max k_a$. This lexicographic order
distinguishes the polynomials. At degree $K$ each factor of that degree
contributes $\sqrt n\,\re w_a>0$. A bounded upper limit on the total
coefficient leaves only finitely many choices of these factors.
Having fixed the coefficients above degree $j$, we thus have,
inductively, finitely many choices for all factors of degree above $j$.
Each such choice contributes a fixed real number at degree $j$,
and degree-$j$ factors again make positive contributions. Hence the set
of possible current coefficients is bounded below and finite below
each bound. This proves finiteness of each group and existence of a
least polynomial in every nonempty subset, by successive minimization.

Write the sum of each group as $\e^{-L}A_L$. By
Lemmas~\ref{lem:amp} and~\ref{lem:uniq}, each $A_L$ is identically
zero or has a nonzero leading Laurent term along the ray. The sector
in Lemma~\ref{lem:uniq} may depend on the finite group. Every zero
identity extends by analyticity throughout the common narrow sector
of the original series.

Suppose there is a least $L_*$ with $A_{L_*}\ne0$. We bound the
remaining groups on $t>0$ after division by $\e^{-L_*}$. Sort them
according to the highest degree $j$ at which they differ from $L_*$.
For each $j$ there are only finitely many choices of factors of degree
above $j$. Fix one such choice and write $a$ for its real contribution
in degree $j$, $b$ for the real coefficient of $L_*$ there, and $S$
for the contribution of the factors of degree exactly $j$. Then
\[
 S=\sum_{k_{a_\nu}=j}\sqrt{n_\nu}\,\re w_{a_\nu}\geq0,
 \qquad a+S\geq b+\delta
\]
for some $\delta>0$, by the finiteness below each bound just proved.
Choose $\eta>0$ small enough that $a+(1-2\eta)S\geq b+\delta/2$
uniformly. This follows by taking the smallest allowed $S$.

The fixed higher-degree factors, after the common higher powers are
cancelled and the divisor $\e^{-L_*}$ accounted for, contribute at
most a polynomial times $\exp((b-a)t^j+O(t^{j-1}))$ by
Lemma~\ref{lem:amp}. In \eqref{eq:uniform} retain
$\exp(-\eta S t^j)$ for absolute summation over the degree-$j$ indices.
It absorbs every fixed polynomial in those indices. The lower degrees
sum absolutely by \eqref{eq:uniform}, at a cost bounded by a polynomial
in $t$. The resulting relative bound is $O(\exp(-c t^j))$ with $c>0$.
Only finitely many choices and degrees occur. These tails cannot
cancel the nonzero leading Laurent term of $A_{L_*}$, a contradiction.
\end{proof}

\section{Squarefree indices and the local independence theorem}

Write $\mathcal R=\Q(\sqrt p:p\text{ prime})$ with positive square
roots. For a finite set $S$ of primes define the external squarefree
part of $n$ by
\[
 \lambda_S(n)=\prod_{\substack{p\notin S\\v_p(n)\text{ odd}}}p,
 \qquad M_S=\prod_{p\in S}p.
\]
All empty products equal $1$. The next lemma assigns an additive
functional to every squarefree integer coprime to $M_S$.

\begin{lemma}\label{lem:mark}
For any finite family of nonzero polynomials $L_a\in\C[t]$, there
exist a finite set $S$ of primes and $\xi\in\C$ with
$L_a(\xi)\ne0$ for all $a$, such that for each squarefree $\ell$
coprime to $M_S$ there is a $\Q$-linear map $\chi_\ell$ on the
$\Q$-span of all $\sqrt n L_a$ into $\C$ satisfying
\begin{equation}\label{eq:mark}
 \chi_\ell(\sqrt n L_a)=
 \begin{cases}
 \sqrt n\,L_a(\xi),&\lambda_S(n)=\ell,\\
 0,&\lambda_S(n)\ne\ell.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
For finitely many distinct primes the products of subsets of their square
roots form a basis over $\Q$, and their signs can be changed independently.
Indeed, assuming this for the first $r$ primes, a new square root in the
old field would be a simultaneous eigenvector for all sign changes.
The basis vectors have distinct characters, so the new root would be
a rational multiple of one of them. Squaring contradicts the parity of
the valuation at the new prime. The next quadratic extension thus has
degree two, and all old sign changes extend with either sign on the
new root. This proves the assertion by induction.

Take a basis $E_1,\ldots,E_d$ of the $\mathcal R$-span of the $L_a$.
All their coordinates in this basis lie in
$\mathcal R_S=\Q(\sqrt p:p\in S)$ for one finite $S$.
Put $V_0=\sum_b\mathcal R_S E_b$. The sum
\[
 \bigoplus_{\substack{\ell\text{ squarefree}\\(\ell,M_S)=1}}\sqrt\ell\,V_0
\]
is direct over $\Q$. In each basis coordinate this follows from the
square-root basis for the finitely many primes involved in a proposed
relation. Every $\sqrt n L_a$ lies in the single summand with
$\ell=\lambda_S(n)$, since $\sqrt{n/\ell}\in\mathcal R_S$.
Project to the $\ell$-summand and then evaluate at any fixed $\xi$
avoiding the finitely many roots of all $L_a$.
\end{proof}

\begin{lemma}\label{lem:ms}
Let $\mathcal L_S$ be the set of squarefree positive integers coprime
to $M_S$. Its density is
\[
 d_S=\prod_{p\in S}(1-p^{-1})\prod_{p\notin S}(1-p^{-2})>0.
\]
For real $b\ne0$ one has
$\sum_{\ell\in\mathcal L_S,\ \ell\leq X}\e^{\ii b\sqrt\ell}=o(X)$.
Consequently a finite sum
$\sum_{\nu=1}^r c_\nu\e^{\ii b_\nu\sqrt\ell}$ with distinct real
$b_\nu$ tends to zero along $\mathcal L_S$ only if all $c_\nu=0$.
\end{lemma}
\begin{proof}
Expand $\mu^2(\ell)=\sum_{d^2\mid\ell}\mu(d)$, where $\mu$ is the
M\"obius function. The terms with $d>D$ have total absolute contribution
at most $X\sum_{d>D}d^{-2}\leq X/D$. For fixed $d$ coprime to $M_S$
write $\ell=d^2m$ and split $m$ into the reduced classes modulo $M_S$.
On each progression the sum of $\e^{\ii bd\sqrt m}$ up to $Y=X/d^2$
differs from $1/M_S$ times its integral over $[1,Y]$ by
$O_{b,d,S}(1+\sqrt Y)$, by integration of the absolute derivative.
The integral has the same bound after $v=\sqrt m$ and one integration
by parts. First let $X\to\infty$ at fixed $D$, then $D\to\infty$.
For $b=0$ the count divided by $X$ gives
$\prod_{p\in S}(1-p^{-1})\sum_{(d,M_S)=1}\mu(d)d^{-2}=d_S$.
Expanding the squared modulus of the finite sum and averaging over
$\mathcal L_S\cap[1,X]$ now gives the limit $\sum_\nu|c_\nu|^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bessel}]
Assume a nonzero relation $Q$ as in Proposition~\ref{prop:sep} and
choose one of least total degree in the jet variables. Write
\[
 Q_{a,j}(t)=
 \frac{\partial Q}{\partial X_{a,j}}\bigl((D^vF_b(t))_{b,v}\bigr).
\]
For every variable occurring in $Q$, the corresponding $Q_{a,j}$ is
nonzero as a function. Otherwise a nonzero polynomial of smaller
total degree would be a relation, since the characteristic is zero.
Call these pairs $(a,j)$ active.

Use Lemma~\ref{lem:mark} on the polynomials $L_a=[W_a]_{>0}$.
By Proposition~\ref{prop:sep}, each group satisfies
$\e^{-L(t)}A_L(t)=0$. Multiply this identity by $\chi_\ell(L)$
and sum over $L$, retaining the exponential factor in each term. Additivity on \eqref{eq:phases}
replaces the multiplier on a product by a sum of multipliers on
its individual factors. Thus for every $\ell\in\mathcal L_S$,
\begin{equation}\label{eq:linear}
 0=\sum_{(a,j)\ {\rm active}} Q_{a,j}(t)L_a(\xi)
     \sum_{\lambda_S(n)=\ell}\tau(n)\sqrt n\,D^j h_{a,n}(t).
\end{equation}
Indeed, summing over the unmarked factors in each product produces
the evaluated partial derivative, including its multiplicity.
The absolute value of the multiplier is at most a constant times
$\sum_\nu\sqrt{n_\nu}$, so \eqref{eq:uniform} justifies every
rearrangement. This argument applies the projection only to the
polynomial exponents and requires no continuity of $\chi_\ell$.

Choose one point $t_0$ in the common sector where all active $Q_{a,j}$
are finite and nonzero, each $W_a'$ is nonzero, and the values
$W_a(t_0)$ are pairwise distinct and have positive real parts.
Such a point exists by the identity theorem and the assumptions on the
germs. Set $A_a=W_a(t_0)$, $B_a=W_a'(t_0)$. For each fixed $j$,
\begin{equation}\label{eq:atpoint}
 D^jh_{a,n}(t_0)=
 \sqrt{\frac{\pi}{2 A_a}}\, n^{-1/4}
 (-\sqrt n\,B_a)^j\e^{-\sqrt n\, A_a}
 \bigl(1+O(n^{-1/2})\bigr).
\end{equation}
In fact \eqref{eq:K0} gives the expansion of
$n^{1/4}\e^{\sqrt n W_a}h_{a,n}$ with leading term
$\sqrt{\pi/(2W_a)}$ and error $O(n^{-1/2})$ uniformly on a small
closed disk about $t_0$. Cauchy's estimates bound each fixed
derivative of the error at the center. The leading term in the
product rule differentiates the exponential $j$ times using $W_a'$
each time. Every other term loses at least one factor $\sqrt n$.

Put $\alpha=\min\{\re A_a:(a,j)\text{ active}\}$ and let $J_0$ be
the largest active $j$ among the indices with $\re A_a=\alpha$.
The set $\{n:\lambda_S(n)=\ell\}$ contains $\ell$, and all its other
members are multiples of $\ell$ at least $2\ell$. At $t=t_0$, the
total contribution of these other members to \eqref{eq:linear} is
\[
 O\left(\sum_{n\geq2\ell}n^C\e^{-\alpha\sqrt n}\right)
   =O\left(\ell^{C+1}\e^{-\alpha\sqrt{2\ell}}\right),
\]
for some $C>0$. This follows from \eqref{eq:atpoint},
$\tau(n)\leq2\sqrt n$ and integral comparison. Normalize the identity
\eqref{eq:linear} by dividing through by the positive quantity
\[
 \tau(\ell)\ell^{J_0/2+1/4}\e^{-\alpha\sqrt\ell}.
\]
Terms of higher
real part vanish exponentially and lower derivatives at real part
$\alpha$ contribute $O(\ell^{-1/2})$. It follows that
\[
 \sum_{\substack{(a,J_0)\ {\rm active}\\\re A_a=\alpha}}
 Q_{a,J_0}(t_0)L_a(\xi)\sqrt{\frac{\pi}{2A_a}}\,
 (-B_a)^{J_0}\e^{-\ii(\im A_a)\sqrt\ell}=o(1)
 \qquad(\ell\to\infty,\ \ell\in\mathcal L_S).
\]
The set of indices is nonempty, all coefficients are nonzero, and
the frequencies are distinct because the $A_a$ are distinct with
the same real part. This contradicts Lemma~\ref{lem:ms}.
\end{proof}

\begin{remark}
For $W_1=t^2$ and $W_2=t^2+\ii$ the real parts coincide throughout
the sector, and even the polynomial exponents $L_1,L_2$ agree.
The multiplier in \eqref{eq:linear} retains both contributions at
$n=\ell$. Their relative phase is $\e^{-\ii\sqrt\ell}$, which is
precisely the type of tie resolved by Lemma~\ref{lem:ms}.
\end{remark}

\section{Meromorphic arguments and algebraic pullbacks}

We record two differential field observations, used first on a sector
and then at an ordinary point. Throughout, coefficients and functions
lie in a common differential field of characteristic zero.

\begin{lemma}\label{lem:base}
If $f_1,\ldots,f_m$ are differentially independent over $F$, they remain
so over any extension of $F$ generated differentially by elements
differentially algebraic over $F$. Replacing the derivation $\D$ by
$c\D$ for $c\in F^\times$ preserves differential independence.
Multiplying individual functions by elements of $F^\times$, or adding
elements of $F$ to them, also preserves it.
\end{lemma}
\begin{proof}
For a differentially algebraic element take a nonzero annihilating
polynomial of least order and then least degree in the highest
derivative. Its partial derivative with respect to that derivative
does not vanish on evaluation, by minimality. Differentiating the
relation expresses the next derivative rationally in the preceding
ones over $F$. Induction shows that all derivatives generate a field
of finite ordinary transcendence degree over $F$. This also holds
for any finite collection of such elements.

A purported relation over the larger field uses only finitely many
generators and their derivatives. Let $E$ be the differential field they generate over $F$. Choose a relation over $E$ of least total degree,
and select an occurring $f_i$ and its highest occurring derivative
$\D^r f_i$. The corresponding evaluated partial derivative is nonzero.
By successive differentiation all derivatives of $f_i$ through order
$N>r$ belong to the field generated over $E$ by $f_i,\ldots,\D^r f_i$ and the other functions through order $N+C$,
where $C$ is fixed by the relation. This bounds the transcendence
degree over $F$ of all jets through order $N$ by $(m-1)N+O(1)$,
contrary to $m(N+1)$. The other operations in the statement are
invertible triangular affine changes of each finite jet list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:surface}]
A pole-free argument gives a function meromorphic on all of $X$.
Arguments equal up to sign give equal or opposite functions by oddness.
This proves necessity for $B(g_i)$, and multiplication by $\D g_i\ne0$
in $\M(X)$ preserves the criterion by Lemma~\ref{lem:base}.

For sufficiency, fix a point $x_0$ at which some arguments have poles.
Let $I$ be precisely those indices. Choose a local coordinate $u$
vanishing at $x_0$. For $i\in I$ write
$g_i(u)=a_i u^{-d_i}(1+O(u))$ with $d_i\geq1$, $a_i\ne0$.
Pass to the sectorial coordinate
\[
 u=\kappa t^{-4},\quad |\kappa|=1,\qquad
 x_i(t)=-\ii\sigma_i g_i(\kappa t^{-4}),\quad
 \sigma_i\in\{1,-1\}.
\]
Here and below $g_i$ in a local formula denotes its expression in $u$.
Choose $\kappa$ avoiding the finitely many directions in which some
$a_i\kappa^{-d_i}$ is real. Then choose $\sigma_i$ so that the leading
coefficient of each $x_i$ has positive real part. All $x_i$ take values
in the right half-plane on a common sector about the positive ray.

Define $W_{i,\epsilon}=4\pi\e^{\epsilon\ii\pi/4}\sqrt{x_i}$ for
$\epsilon=\pm1$. These are meromorphic germs in $1/t$, with poles of order
$2d_i$ at infinity, with leading coefficients of positive real part.
Indeed $x_i$ is a nonzero constant times $t^{4d_i}$ times a convergent
unit tending to $1$, and the chosen square root agrees with the principal
branch on the sector. The germs are pairwise distinct. Equality after
squaring would force $\epsilon x_i=\epsilon' x_j$, hence
$g_i=\pm g_j$ as germs and therefore on $X$. For $i=j$ equality
requires $\epsilon=\epsilon'$.

By Theorem~\ref{th:bessel} all $2|I|$ functions $H(W_{i,\epsilon})$
are differentially independent over $\K$. In particular their pair
sums are independent, since replacing each pair by its sum and one of
its entries is an invertible linear change at every derivative order.
Equations \eqref{eq:ct} and \eqref{eq:ko} give
\[
 B(g_i)=-4\pi\ii\sigma_i\bigl(H(W_{i,+})+H(W_{i,-})\bigr)+R_i,
\]
where $R_i$ is differentially algebraic over $\K$.
Indeed $D\log x_i=x_i'/x_i$ and
$D\cot v=-(Dv)(1+\cot^2v)$ for $v=\pi\ii x_i\in\K$.
Lemma~\ref{lem:base} applied before the affine change proves independence
of these $B(g_i)$ over $\K$. The derivation $\D$ in this coordinate
is $(Dz)^{-1}D$ with $Dz\in\K^\times$, so the result holds for $\D$.
In particular it holds over the field of meromorphic germs in $u$.

Suppose now that a nonzero polynomial relation over $\M(X)$ exists,
and choose one involving as few distinct arguments as possible.
Take a pole $x_0$ of one of those arguments. The complement $U$ of
the pole sets is connected, since a path in $X$ encounters only
finitely many points of a closed locally finite set on its compact
image and can be rerouted through punctured coordinate disks.
Thus the relation continues meromorphically to the sector just used.
For $j\notin I$ all $\D^v B(g_j)$ are meromorphic at $x_0$, even
if $g_j(x_0)$ is a pole of $B$. Group the polynomial by its monomials
in the jets with indices in $I$ and evaluate all other jets as
coefficients. At least one such coefficient is nonzero as a germ.
Otherwise a nonzero coefficient polynomial would give a relation
in fewer arguments by continuation, or a nonzero meromorphic
coefficient alone would vanish. This contradicts the local independence
over the meromorphic germ field. The sufficiency follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:alg}]
The given branches generate a finite extension of $\C(z)$. On its
smooth compact connected curve the $g_i$ are single-valued meromorphic
functions. Each has a pole by compactness. Theorem~\ref{th:surface}
gives independence over this function field and hence over $\C(z)$.
Restriction to a common ordinary open set is injective by continuation.
Applying Lemma~\ref{lem:base} in the field of local germs now allows
the stated differentially algebraic coefficients. This last step
requires no continuation of those coefficients to a pole.
\end{proof}

\begin{corollary}
For arbitrary nonconstant algebraic arguments the ideal of polynomial
relations among the derivatives of the $B(g_i)$ over $\C(z)$ is
generated by the identifications
$X_{i,j}=\sigma X_{a,j}$ for $g_i=\sigma g_a$, $\sigma=\pm1$,
where $a$ represents a sign class. For the pullback coefficients all
these identifications have positive sign.
\end{corollary}
\begin{proof}
Substitution of the identifications leaves a polynomial ring on the
representatives. Evaluation there is injective by Theorem~\ref{th:alg}.
For pullback coefficients the two signs from the argument derivative
and from oddness multiply to $1$.
\end{proof}

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on differential independence under algebraic substitutions in a meromorphic function that encodes integer factorizations.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{Bal}
W. Balser, \emph{From Divergent Power Series to Analytic Functions},
Lecture Notes in Mathematics \textbf{1582}, Springer, Berlin, 1994.
\href{https://doi.org/10.1007/BFb0073564}{doi:10.1007/BFb0073564}.

\bibitem{DG}
A. Dixit and R. Gupta, \emph{On squares of odd zeta values and analogues
of Eisenstein series}, Adv. in Appl. Math. \textbf{110} (2019), 86--119.
\href{https://doi.org/10.1016/j.aam.2019.06.003}{doi:10.1016/j.aam.2019.06.003}.
Preprint \href{https://arxiv.org/abs/1901.10373}{arXiv:1901.10373}.

\bibitem{Hel}
J. Helminen, \emph{Arithmetic independence of actions and differential
transcendence: the Stokes rank bound, marked resurgent variations,
and cross-family unification}, preprint, 2026,
\href{https://hexagonmath.org/pdf/2612.06783v4}{Hexagon 2612.06783v4}.

\bibitem{Ko}
N. Koshliakov, \emph{On an extension of some formulae of Ramanujan},
Proc. London Math. Soc. (2) \textbf{41} (1936), 26--32.
\href{https://doi.org/10.1112/plms/s2-41.1.26}{doi:10.1112/plms/s2-41.1.26}.

\bibitem{Os}
A. Ostrowski, \emph{\"Uber Dirichletsche Reihen und algebraische
Differentialgleichungen}, Math. Z. \textbf{8} (1920), 241--298.
English translation by E. C. Hansen, Y. Stone and J. Wolfson,
\href{https://arxiv.org/abs/2211.02088}{arXiv:2211.02088}.
\end{thebibliography}
\end{document}